\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Joint cancellation of polynomial amplitude drift with equal-duration pulses},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}

\newcommand{\RR}{\mathbb R}
\newcommand{\id}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Polynomial amplitude drift]{Joint cancellation of polynomial amplitude drift with equal-duration pulses}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}

\newcommand{\lin}{\operatorname{span}}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Pol}{\mathcal P}
\newcommand{\Lie}{\mathfrak g}

\begin{document}

\begin{abstract}
Consider consecutive equatorial $\pi$ pulses of equal duration whose
only control variables are their phases. An unknown scalar amplitude
error along the active axis is a polynomial in time of degree at most
$n$. For every fixed $r\ge1$ we prove existence of phases cancelling
every error coefficient of total degree one through $r$, including
all mixed terms, at every count $N\ge\exp(C_r\log^2(n+2))$.
One may prescribe any equatorial half-turn at odd counts and any
vertical rotation at even counts, up to global phase. The independent
error equations have full differential rank at a solution.
We construct a sparse family of signed moment cancellations, rotate
selected prefixes and fill the intervening sites with solutions for
lower polynomial degree. At first order a separate sharp multiplicity
theorem gives the asymptotic minimum odd count $4(n+1)^2/\pi^2$.
\end{abstract}
\maketitle

\section{The error model and results}

Let $X=-i\sigma_x$, $Y=-i\sigma_y$, $Z=-i\sigma_z$ for the Pauli
matrices, so $[X,Y]=2Z$ and cyclically. Put
$A_\theta=X\cos\theta+Y\sin\theta$. We consider a single qubit driven
by $N$ consecutive rectangular $\pi$ pulses, of fixed ideal Rabi rate
$\Omega>0$ and common duration $\Delta=\pi/\Omega$. During pulse
$l$ the generator is
\[
                 \tfrac12(\Omega+\beta(t))A_{\phi_l}.
\]
Here $\beta$ is real. The angles $\phi_l$ are chosen once for the
class of drifts. There are no gaps, detuning errors, other noise
terms or costs for changing phases in this model. The error propagator
is the inverse of the ideal propagator times the actual propagator.
Throughout, a target gate is specified up to global phase.

\begin{theorem}\label{main}
Fix an integer $r\ge1$. For every integer $n\ge0$ and every integer
\begin{equation}\label{count}
                         N\ge\exp(C_r\log^2(n+2))
\end{equation}
there are phases such that for every polynomial $\beta$ of degree at
most $n$ the error propagator is identity through total degree $r$
in its $n+1$ coefficients at zero. All mixed terms are included.
For odd $N$ the ideal gate may be any prescribed $A_\gamma$. For even
$N$ it may be any prescribed $\exp(\gamma Z)$. The phases can be
chosen so the derivative of the independent logarithmic error
coefficients is onto, even with the ideal gate fixed. If the prescribed
gate has algebraic matrix entries the phases can have algebraic sines
and cosines.
\end{theorem}

The bound is a sufficient count for each fixed $r$. We make no claim
that the constant or the sequences would be practical. In particular,
vanishing of a Taylor polynomial gives no uniform performance at a
fixed nonzero error amplitude as $N$ increases. Section~\ref{sec:remainder}
gives a direct error bound at finite $N$.

\subsection{Relation to earlier work}
Su, Bruinsma and Campbell \cite{SBC} introduced the polynomial drift
constraints of interest here and discussed the role of mixed terms
beyond first order. Their equations (20), (22), (27) and (36) give
the gate constraint, the phase change and the first-order moment
system. They gave low-degree pulse designs. The mixed condition in
Theorem~\ref{main} requires all Taylor coefficients to vanish as
polynomials in the independent drift coefficients.

Arbitrary-order correction for a common systematic error has a
substantial history. Brown, Harrow and Chuang \cite{BHC} use
commutator words, and Low, Yoder and Chuang \cite{LYC} treat
equiangular gates, including broadband compensation with a common
angle error. Dynamically corrected gates \cite{KLV} and time-dependent
dynamical control \cite{WL} use other hypotheses on the available
controls and the perturbations. In particular, Jiang and Imambekov
\cite{JI} already prove cancellation of ordered mixed time powers
in their nonidentity Pauli sectors for nested dynamical decoupling.
Their condition $s+\sum p_i\le N_{\rm DD}$ covers $s\le r$,
$p_i\le n$ at $N_{\rm DD}=r(n+1)$ in that model. It uses perfect
instantaneous refocusing at selected nonuniform times acting on a
system--bath interaction. In the present problem the perturbation
multiplies each finite pulse along its own axis. The full sequence
also has a prescribed gate and uses every time cell. Related
waveform-selective constructions \cite{HB} treat leading-order
errors for prescribed waveforms with flexible controls. We distinguish
joint cancellation here from statements about individual ordered
filter functions \cite{PV}.

\subsection{Reduction to polynomial samples}\label{sec:model}
Write
\[
 f(j)=\tfrac12\int_{j\Delta}^{(j+1)\Delta}\beta(t)\,dt,\qquad
 g_l=\sum_{a=1}^l(-1)^a\phi_a,\qquad g_0=0.
\]
The ideal rotation and error commute within one pulse.
The identity $A_\phi^{-1}A_\psi A_\phi=A_{2\phi-\psi}$ gives
the interaction-frame error product, with earlier factors on the right,
\begin{equation}\label{eq:product}
 U(f)=\prod_{j=N-1}^{0} \exp\big(f(j) A_{\theta_{j+1}}\big),
       \qquad \theta_l=-g_l-g_{l-1}.
\end{equation}
Indeed each preceding pulse reflects the angle, with the first
pulse giving the outermost reflection. This gives precisely
$\theta_l=-(-1)^l\phi_l-2\sum_{a<l}(-1)^a\phi_a$.
The map is integer triangular with diagonal $\pm1$, hence is an
automorphism of the phase torus. In particular one may prescribe the
$\theta_l$ independently. The elementary product
$A_{\phi_2}A_{\phi_1}=-\exp((\phi_2-\phi_1)Z)$ gives ideal gate
$A_{-g_N}$ at odd $N$ and $\exp(g_NZ)$ at even $N$, up to sign.

For $\beta(t)=t^p$, $f(j)$ is $\Delta^{p+1}$ times
$((j+1)^{p+1}-j^{p+1})/(2(p+1))$ with leading coefficient
$\Delta^{p+1}/2$. Thus passage to integrated cell polynomials
is invertible. Any affine time change of nonzero slope and any
nonzero common scaling of $f$ are also invertible linear changes
of drift coordinates. They preserve vanishing of the joint coefficients
and differential rank at each fixed length.

\subsection{First order}
Let $N_1(n)$ be the least odd count cancelling through first order
for a prescribed equatorial half-turn. A common shift of all $\theta_l$
conjugates the error and shifts $g_N$ by the negative of that angle
for odd $N$. Thus the first-order equations reduce exactly to
\begin{equation}\label{eq:first}
                  \sum_{j=0}^{N-1} e^{i\theta_{j+1}} j^p=0
                     \qquad (0\le p\le n).
\end{equation}
They ask that a length-$N$ polynomial with unimodular coefficients
have a zero of multiplicity at least $n+1$ at one, by the falling
factorial basis. The all-length estimate of \cite{E} gives a solution
at every odd $N\ge32(n+1)^2$. The sharper asymptotic theorem in
\cite{S} gives
\begin{equation}\label{eq:firstcount}
                         N_1(n)\sim\frac{4}{\pi^2}(n+1)^2 .
\end{equation}
Indeed, for each $0<\epsilon<\pi/2$ the maximal order is between
$(\pi/2\pm\epsilon)\sqrt N$ at all sufficiently large lengths.
Use the upper inequality to bound $N_1(n)$ below and round
$((n+1)/(\pi/2-\epsilon))^2$ up to the next odd count for the
upper bound. We use \cite{S} only for \eqref{eq:firstcount}.
Theorem~\ref{main} is independent of both multiplicity results.

\begin{example}\label{ex:F}
For the five-pulse $F_1$ example in \cite[Eq.~(51)]{SBC}, the
toggling angles are $(\alpha,-\alpha,0,-\alpha,\alpha)$ with
$\cos\alpha=-1/4$ and $\sin\alpha=\sqrt{15}/4$.
Take $f(j)=a+b(j-2)$. The linear equations hold by the reflection
symmetry and $1+4\cos\alpha=0$. The quadratic log term along $Z$ is
\[
 \sum_{j>k} \sin(\theta_{k+1}-\theta_{j+1})
              (a+b(j-2))(a+b(k-2))=\frac{\sqrt{15}}2\,ab .
\]
This follows by the ten pairwise brackets with coefficient $1/2$.
Both pure quadratic terms vanish in these coordinates. The mixed
term remains.
\end{example}

\section{Logarithmic coordinates and the starting degrees}\label{sec:base}

Let $v(t)=(1,t,\ldots,t^n)$ and $F_u(t)=u\cdot v(t)$. Work over
the real polynomial ring in $u_0,\ldots,u_n$ modulo monomials of
total degree above $r$, taking complex entries for the matrices.
Let $\Pol_k$ be the degree-$k$ real homogeneous component.
The logarithm of \eqref{eq:product} for a linear choice of $f$ in
$u$ lies in the nilpotent real Lie algebra
\begin{equation}\label{eq:lie}
 \Lie=\bigoplus_{k=1}^r\Pol_k\otimes V_k,\qquad
 V_k=
 \begin{cases}
       \lin_\RR(X,Y)& k\text{ odd},\\
       \RR Z & k\text{ even}.
 \end{cases}
\end{equation}
Indeed brackets respect the displayed parity and the
Baker--Campbell--Hausdorff series terminates. The logarithm and
exponential are inverse finite polynomials at identity and zero
in the augmentation ideal. Vanishing of the log in \eqref{eq:lie}
is equivalent to identity through total degree $r$ in the error
product. Regularity means surjectivity of its differential in the
pulse angles onto \eqref{eq:lie}. In particular, its dimension
\[
         D=\sum_{k=1}^r(1+\id_{\{k\ {\rm odd}\}})\binom{n+k}k
\]
counts independent outputs. A common angle shift is in the kernel
at a zero. Hence $N\ge D+1$ is necessary at a regular zero, with
no such inference at singular zeros.

Use the sum of operator norms of the matrix coefficients as the norm
in the truncated algebra. It is submultiplicative. For maps on a
parameter cube, add the supremum of the derivative norm in unit
maximum-norm directions to the supremum of the value norm.
This $C^1$ norm is also submultiplicative. On $\Lie$, changes between
coefficient norms cost at most a polynomial in $n+1$ for fixed $r$.

\begin{lemma}\label{lem:contraction}
Suppose $G(0)=0$, $DG(0)$ has a right inverse $J$ of norm at most
$K\ge1$, and $\|D^2G\|\le B$ with $B\ge1$ on the unit cube.
Every $G_*$ with $\|G_*-G\|_{C^1}\le1/(8BK^2)$ there has a regular
zero.
\end{lemma}
\begin{proof}
On $\|y\|\le\rho=1/(4BK^2)$ use $y\mapsto y-G_*(Jy)$.
Its derivative has norm at most $BK^2\rho+K/(8BK^2)\le1/2$,
and at zero its norm is at most $\rho/2$. The contraction stays
in the ball and at its fixed point $DG_*(Jy)J$ is invertible.
\end{proof}

For fixed $r$ let $T_r(n)$ be the least positive integer such that
every count from that integer on admits a regular zero for polynomial
degree at most $n$, ignoring the gate for now.

\begin{lemma}\label{lem:base}
For every fixed $n,r$, $T_r(n)$ is finite.
\end{lemma}
\begin{proof}
First use abstract factors $\exp(bu_p A)$, with $A=X$ or $Y$ and
$b$ a signed constant or a linear function of a parameter. For a
monomial $u_{p_1}\cdots u_{p_k}$ and a requested basis axis of $V_k$
make a word $W$ with $W(0)=I$ whose log derivative at zero starts
in degree $k$ with just this monomial on that axis. Begin with
$\exp(tu_{p_k}A)$. To add each preceding index replace the current
word by
\[
          \exp(u_{p_l} B)\,W\,\exp(-u_{p_l} B)\,W^{-1}
\]
for a fixed perpendicular equatorial basis axis $B$. The derivative
is multiplied by $\exp(\ad_{u_{p_l}B})-I$, whose leading term is
the bracket with $u_{p_l}B$. The leading axis cycles between $A$
and $Z$ with signed coefficient $\pm2^{k-1}$ after all $k-1$
brackets. Choose $A$ for the required direction and scale the initial
parameter by the reciprocal of that coefficient. Word inversion uses
negative factors in reverse order. Repeated indices are allowed.

Use one parameter per basis output and take the product of these
words. The log derivative at the origin is triangular by degree
with identity diagonal. Substitution of $\delta u$ for $u$ with
any $\delta>0$ scales its rows by nonzero factors $\delta^k$.
Schedule the resulting finite list of letters on equal subintervals
of $[0,1]$, reading the product chronologically from right to left.
On a letter interval $I$ assigned to $u_p$, the positive definite
Gram matrix of $1,t,\ldots,t^n$ on $I$ gives a real polynomial $h$
such that
\[
                       \int_I h(t)F_u(t)\,dt=u_p .
\]
All the finitely many such polynomials are bounded on their
intervals. Take $\delta>0$ small enough that $g(t)=\delta b h(t)$
has $|g|\le1/2$ throughout the parameter cube for every letter.
The integral with the single axis $g(t)A$ realizes the scaled
letter since all generators in that interval commute.

To use actual phases, take $f(j)=F_u(j/N)/N$. Assign sites
$j/N$ to the half-open intervals above. In each interval group
successive sites in pairs. For a pair starting at $t=j/N$ use
the axes
\[
          g(t)A+\sqrt{1-g(t)^2}\,B,\qquad
          g(t)A-\sqrt{1-g(t)^2}\,B
\]
in this order with $B$ perpendicular to $A$. At most one leftover
site per interval is assigned the fixed axis $X$.
These are all smooth unit directions in the equatorial plane.

For fixed $n,r$ the pair product differs from
$\exp(2g(t)F_u(t)A/N)$ in the $C^1$ norm by $O(N^{-2})$.
In degree one this follows from the change of $F_u$ over one
grid step. In higher degrees there are at least two factors of
$1/N$. Products of any consecutive pulses or replacements are
bounded in $C^1$ since each factor is identity plus $O(1/N)$.
Telescoping all replacements and omitting the bounded number
of extra factors thus costs $O(1/N)$. On each interval the new
exponents commute, and their sums and parameter derivatives are
Riemann sums with error $O(1/N)$, including endpoint cells.
The polynomial log preserves this $C^1$ convergence. The limiting
log is the scaled abstract word log, with a regular zero at the
origin. Apply Lemma~\ref{lem:contraction}. Surjectivity through
the auxiliary parameters implies surjectivity in the full phase
variables. This works for every sufficiently large integer length.
\end{proof}

Only $n=0,1$ of Lemma~\ref{lem:base} will be needed below. The same
qualitative argument applies to a fixed finite family of real-valued
drift modes linearly independent on $[0,1]$ and real analytic on a
neighborhood of that interval. Use the Gram duals of their
restrictions on each interval. These restrictions
remain linearly independent by analyticity. For the actual integrated
samples, replacing $F_u(j/N)/N$ by
$\int_{j/N}^{(j+1)/N}F_u(t)\,dt$ costs $O(N^{-2})$ per cell
for fixed modes. This observation concerns regular zeros without
a specified gate, with constants depending on the modes.

\section{A sparse system of exact moment cancellations}\label{sec:sparse}

We now hold $r$ fixed and let $n\ge2$ vary.
Throughout, polynomial bounds in $n+1$ may depend on $r$ in both
degree and leading constant. Write
\[
 q=rn+1,\qquad T=2r+1,\qquad d=\binom{n+1+r}{r}-1 .
\]
Thus $d$ counts scalar monomials in the drift variables with degrees
from $1$ to $r$.

There exists a polynomial $Q$ with coefficients in $\{0,\pm1\}$,
constant coefficient $1$, length $b=O((n+2)^3)$ and order at least
$n+1$ at one. Indeed for every subset of $\{0,\ldots,B-1\}$ record
its power sums of orders $0,\ldots,n$, taking $0^0=1$. At most
$(2B^{n+1})^{n+1}$ tuples occur, fewer than $2^B$ for
$B=C(n+2)^3$ with a sufficiently large absolute integer $C$.
Subtract the indicator polynomials of a collision, divide out its
lowest power and change sign if needed. This is the usual counting
argument for equal power sums.

Set
\[
           M=2^T b,\qquad W=M(1+3q(T+b-1)),\qquad L=2dW.
\]
On the grid of $L$ sites make $2d$ consecutive intervals of $W$
sites each. An interval beginning at site $aL$ has anchor
$a=iW/L$ for $0\le i<2d$. We will prescribe active sites in that
interval. The other sites will be filled in Section~\ref{sec:fill}.
Choose an integer $m\in\{r+1,\ldots,2r+1\}$, independently choose
integers $q\le c_j<2q$ for $1\le j\le m$, and set $c_j=3q$ for
$m<j\le T$. Use the nonzero coefficients of
\begin{equation}\label{eq:sparse}
               -Q(x^{2^T+3qM})\prod_{j=1}^T(1-x^{2^{j-1}+M c_j})
\end{equation}
as signs at their indicated offsets. Every digit choice has its own
residue modulo $M$ by the $T$ binary digits followed by a digit in
$\{0,\ldots,b-1\}$. Hence the coefficients are $0,\pm1$, and
the degree is at most $M-1+3qM(T+b-1)=W-1$.
The factor $Q$ makes all power sums through degree $n$ vanish,
also after translation by the interval start.

The only terms with offsets strictly below $2qM$ are the negative
constant and the $m$ positive singletons from the chosen $c_j$.
Consequently the signed sum of the vectors $v$ on this prefix at
times normalized by $L$ is
\begin{equation}\label{eq:prefix}
           w=\sum_{j=1}^m v(t_j)-v(a),\qquad
           t_j=a+(2^{j-1}+M c_j)/L.
\end{equation}
Let $\mathcal W_a$ denote all such choices. They have entries
bounded in terms of $r$ alone.

\begin{lemma}\label{lem:interp}
For each half of the grid one can choose one $w$ from each of its
$d$ anchor families so that the matrix with rows
$(w^\alpha)_{1\le|\alpha|\le r}$ is invertible and every entry
of its inverse is bounded in modulus by $\exp(C_r n\log(n+2))$.
\end{lemma}
\begin{proof}
Fix one anchor. We first show that if a real polynomial $P$ of total
degree at most $r$ has absolute value at most one on $\mathcal W_a$,
then every coefficient satisfies the claimed bound. For each $m$,
substitution of \eqref{eq:prefix} gives a polynomial of degree at
most $rn=q-1$ in each $t_j$. The values are known to be bounded by
one on the full $q$-node tensor grid. Each univariate Lagrange
numerator has coefficient sum in absolute value at most $2^{q-1}$
since the nodes lie in $[0,1]$. Each denominator has modulus at
least $(M/L)^{q-1}$ by the spacing. Tensor interpolation thus
bounds the coefficient sum after substitution by
\[
           [q(2L/M)^{q-1}]^m\le \exp(C_r n\log(n+2)).
\]
This bound is preserved on setting any subset of the variables equal
to $a$.

Define $H(z,y)=P(zv(a)+(0,y_1,\ldots,y_n))$ and
$D(t)=(t^p-a^p)_{1\le p\le n}$. The preceding specialization bounds
the coefficients of
\[
              H\left(m-1,\sum_{j=1}^k D(t_j)\right)
                         \qquad(0\le k\le r)
\]
for each of the $r+1$ values $m-1=r,\ldots,2r$.
Recover the coefficients in $y$ by descending degree $k$.
Subtract the already recovered degrees above $k$. For
$p_1,\ldots,p_k\in\{1,\ldots,n\}$ let $\alpha_p$ count the
occurrences of $p$ in this list. The coefficient of
$t_1^{p_1}\cdots t_k^{p_k}$ remaining is
\[
               \left(\prod_{p=1}^n\alpha_p!\right)
                    [y^\alpha]H(m-1,y).
\]
Indeed every variable must appear and each of the at most $k$
factors can supply only one of them. This accounts for repeated
indices and excludes lower degrees. For $k=0$ take $H(m-1,0)$.
Each subtraction costs a polynomial factor in $n+1$ because there
are polynomially many coefficients and each substituted monomial
has coefficient norm at most $(2r)^r$. There are only $r+1$ stages.
Interpolate in $z$ at the fixed nodes and substitute $z=x_0$,
$y_p=x_p-x_0a^p$. This proves the claim for $P$.

In particular the available rows at each separate anchor span
$\RR^d$, since a vanishing nonzero polynomial could be scaled
arbitrarily. Hence one may choose independent rows successively.
Among the finite choices with one row per anchor in the given half
choose a matrix $A$ maximizing $|\det A|$. For its row $i$, the
polynomial with coefficient vector equal to column $i$ of $A^{-1}$
has modulus at most one on that row's own family. This is the
determinant ratio on replacing row $i$ alone. Apply the local
coefficient bound to every column.
\end{proof}

\section{Rotating selected prefixes}\label{sec:rank}

Use the selections from Lemma~\ref{lem:interp}. In each interval of
the first half assign the active signs to the axis $A=X$, and in
the second half use $A=Y$. For each interval rotate only its active
prefix axes by a common angle $\tau$ for that interval, preserving
their signs. Let $B$ be the positive quarter turn of $A$ in the
plane. With drift $F_u$ on the normalized grid, the signed sum on
the full interval vanishes. The prefix contributes $w\cdot u$
and the suffix its negative. Commutativity within each piece gives
the exact interval product
\begin{equation}\label{eq:block}
                     e^{-\xi A}e^{\xi(A\cos\tau+B\sin\tau)},
                     \qquad \xi=w\cdot u .
\end{equation}
The product starts at identity when $\tau=0$. Differentiating the
second exponential by its series, the log derivative at zero in the
truncated algebra is
\begin{equation}\label{eq:der}
 \int_0^1 e^{-t\xi\ad_A}\xi B\,dt
                  =\sum_{k=1}^r\frac{\xi^k}{k!}(-\ad_A)^{k-1}B .
\end{equation}
The odd directions are along $B$ and the even ones along $Z$.
For $|\alpha|=k$ the corresponding coefficient of $u^\alpha$
is $\pm2^{k-1}w^\alpha/\prod_p\alpha_p!$.

Let $G$ be the log of the product of the active pulses as a function
of the $2d$ prefix parameters. At zero the derivatives simply add
since all the unperturbed interval products are identity. Equation
\eqref{eq:der} gives the transposed matrices of Lemma~\ref{lem:interp}
up to bounded invertible row scalings at fixed $r$. Use the first
half for the odd $Y$ and all even $Z$ output coordinates and the
second half for the odd $X$ coordinates, setting that half's even
coordinates to zero. Thus $DG(0)$ has a right inverse of norm at
most $\exp(C_r n\log(n+2))$, absorbing polynomial factors for the
coordinate norms.

On the unit parameter cube $\|D^2G\|$ is bounded by a polynomial
in $n+1$. In \eqref{eq:block} there are $4d$ exponentials in total
and their exponents and first two derivatives have coefficient norm
$O_r(n+1)$. Each surviving term of their product uses the nonconstant
part of at most $r$ factors, with the same property after differentiation.
The truncated log has fixed degree. This proves the bound.
By Lemma~\ref{lem:contraction}, a sufficient condition for a
perturbed map $G_*$ to have a regular zero is
\begin{equation}\label{eq:epsilon}
      \|G_*-G\|_{C^1}\le \epsilon_n:=\exp(-C_* n\log(n+2))
\end{equation}
for a sufficiently large $C_*$ depending only on $r$.

\section{Filling every site}\label{sec:fill}

The active system thus far has omitted the zero coefficients of
\eqref{eq:sparse}. An empty site cannot be implemented by a pulse
of zero strength. We now use the lower-degree construction to
occupy all unused cells.

\begin{proposition}\label{prop:recurrence}
For $n\ge2$, $k=\lfloor n/2\rfloor$ and fixed $r\ge1$,
\begin{equation}\label{eq:rec}
       \log T_r(n)\le C'_r\log(n+2)+(1+r/k)\log T_r(k).
\end{equation}
\end{proposition}
\begin{proof}
Put $S=T_r(k)$ and $D_0=\lfloor N/L\rfloor$, with $L$ the sparse
grid length in Section~\ref{sec:sparse}. Assume first that
$D_0\ge4(n+1)S$. Put an active pulse of coarse site $i$ at the
actual site $iD_0$. Use the actual time parametrization
$f(j)=F_u(j/(LD_0))$, preserving the active times exactly. The
first active site is zero. Consecutive active sites leave gaps
of at least $D_0-1$ cells, and the terminal gap has that many
as well since the last active site is at most $(L-1)D_0$. Split each
gap into pieces with lengths between $S$ and $2S$ by division with
remainder, adding the remainder to the final full piece. Assign a
degree-$k$ zero through order $r$ to each piece. These phases are
fixed in the global interaction frame, independent of all active
parameters.

\smallskip
\noindent\emph{Error of one piece.}
For a piece beginning at $j_0$, put $t_0=j_0/(LD_0)$ and write
$t=t_0+x$, $0\le x\le 2S/(LD_0)$. Substituting the degree-$k$
Taylor polynomial of $F_u(t_0+x)$ at $x=0$ makes its product
exactly identity in the truncated ring. Indeed that substitution
is a polynomial in its local site index of degree at most $k$,
with coefficients linear in $u$.
All times are below $1+1/D_0$, so powers through $n$ are bounded by
$e^{n/D_0}\le2$. By $\binom p l\le n^l$, both the true and the
substituted exponents have coefficient norm at most $C(n+1)$ and
their differences have norm at most
\[
                  C(n+1)\left(\frac{2nS}{LD_0}\right)^{k+1},
\]
using the geometric tail with ratio at most $1/2$. In degree
$h\le r$ a piece of length at most $2S$ has $O_r(S^h)$ choices for
the orders of its factors. Every contribution uses $h$ linear
exponents, with denominators at least one. Telescoping the $h$
factors in a difference uses the tail bound at least once. Thus the
actual product of the piece differs from identity by at most
\begin{equation}\label{eq:one}
             C_r((n+1)S)^r\left(\frac{2nS}{LD_0}\right)^{k+1}.
\end{equation}
The derivative of this difference in the active angles is zero.

\smallskip
\noindent\emph{Interleaved products.}
Put $H=D_0/S$. There are at most $N/S\le2LH$ pieces. Write the
active factors as $1+a_i$ and the intervening products as $1+e_j$.
Let $U=\sum_i\|a_i\|_{C^1}$ and $E=\sum_j\|e_j\|$. The first is
polynomially bounded in $n+1$ since there are at most $L$ active
sites. From \eqref{eq:one} the second satisfies
\begin{equation}\label{eq:error}
       E\le 2C_r(n+1)^r S^r(2n)^{k+1}L^{-k} H^{-k}.
\end{equation}
Denote the full and sparse products by $\Pi_*,\Pi$. The
nonconstant parts have positive degree. Expansion in the prescribed
chronological order therefore gives
\[
          \|\Pi_*-\Pi\|_{C^1}
          \le \sum_{j=1}^r\sum_{l=0}^{r-j}
                         \frac{E^jU^l}{j!\,l!}.
\]
Indeed choosing both subsets fixes the order, and the elementary
symmetric sums of norms are bounded by the indicated powers divided
by factorials. No commutation across pieces is required. If $E\le1$
this is at most a polynomial in $n+1$ times $E$, and both products
have polynomial norms. The truncated log preserves this form of
bound by telescoping each power through degree $r$.

\smallskip
\noindent\emph{Choice of length.}
It suffices to take
\[
                      H\ge(n+2)^A S^{r/k}
\]
for $A$ sufficiently large depending only on $r$. Indeed it ensures
$D_0\ge4(n+1)S$. In \eqref{eq:error} drop $L^{-k}\le1$ and
absorb the polynomial losses into $(n+2)^c$. Since
$(2n)^{k+1}\le(n+2)^{4k}$, the resulting bound for $E$ and the
log perturbation is at most $(n+2)^{c+4k-Ak}$, first ensuring
$E\le1$ and then \eqref{eq:epsilon} since $k\ge n/3$.
The regular zero in the prefix parameters is also regular in all
phases. Every $N\ge\lceil2L(n+2)^A S^{1+r/k}\rceil$ meets this
requirement by the floor bound for $D_0$. Since $L$ is polynomial
in $n+1$, taking logarithms proves \eqref{eq:rec}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Iterate \eqref{eq:rec} by halving until reaching one. The positive
successor indices at least double in reverse order, so the sum of
their reciprocals is less than two. Thus every partial product of
the multipliers $1+r/k$ is at most $e^{2r}$. The number of steps is
$O(\log(n+2))$, each additive contribution before multiplication
at most $O_r(\log(n+2))$. Lemma~\ref{lem:base} supplies the starting
values. Hence $\log T_r(n)\ll_r\log^2(n+2)$.

Solving $\theta_l=-g_l-g_{l-1}$ gives
$g_N=\sum_{l=1}^N(-1)^{N-l+1}\theta_l$. At odd length a common
shift conjugates the error and changes $g_N$ by the negative of the
shift. At even length split into two odd blocks of length at least
$T_r(n)$, possible for all even $N\ge 2(T_r(n)+1)$.
Translation of a cell polynomial is an invertible linear change of
the coefficients. Each block therefore gives a regular zero in the
global time parametrization. At their product, varying the parameters
of just one block already gives an onto differential since both
truncated products are identity. Independent common shifts $c,d$
in the two blocks conjugate the respective errors and change $g_N$
by $c-d$. Thus one can prescribe the desired gate, enlarging $C_r$
if necessary. In either parity there is a direction in the error
kernel moving the gate with nonzero derivative. Subtracting a multiple
of that direction from any variation shows that restricting to the
gate leaves the error differential onto.

Finally use the cell monomial parametrization $f(j)=\sum u_p j^p$.
All error and gate equations are polynomial in the real and imaginary
parts of unit phases and in the given gate entries. Derivatives in
angles use the circle tangent field $(-y,x)$ in coordinates $(x,y)$.
An appropriate full-rank minor is nonzero, another semialgebraic
condition. With algebraic gate entries, transfer to the real closed
field of real algebraic numbers gives algebraic phase coordinates.
No arithmetic condition on angles in radians is implied.
\end{proof}

\section{A finite error bound}\label{sec:remainder}

For actual real cell errors $f_j$ and any real polynomial proxy $p_j$ of
degree at most $n$ in $j$, put $A=\sum_j|p_j|$ and
$E=\sum_j|f_j-p_j|$. Under the cancellation of Theorem~\ref{main},
for trace fidelity $\mathcal F=|\tr U(f)|^2/4$ one has
\[
              \sqrt{1-\mathcal F}\le\|U(f)-I\|_{\rm op}
                      \le E+\frac{A^{r+1}}{(r+1)!}.
\]
Indeed for real $\lambda$ the order-$k$ derivative of a factor
of $U(\lambda p)$ has operator norm $|p_j|^k$. The product rule and
multinomial theorem bound the order-$k$ derivative of the product by
$A^k$. Apply Taylor's integral remainder from zero to one, using the
vanishing of the first $r$ derivatives. Telescoping the unitary
factors bounds $\|U(f)-U(p)\|_{\rm op}$ by $E$. For the first
inequality, the two eigenvalues of $U(f)$ are $e^{\pm i\gamma}$,
so $\sqrt{1-\mathcal F}=|\sin\gamma|$.

For a continuous drift on $[0,N\Delta]$ and real polynomial proxy $p(t)$
use the integrated cells. Then $A\le\frac12\int|p|$ and
$E\le\frac12\int|\beta-p|$ on that interval. These deterministic
bounds can deteriorate at long durations. The count theorem asserts
existence for a specified error model and finite Taylor order.
It supplies neither a stochastic noise guarantee nor an experimental
performance claim.

\section*{Research provenance}
OpenAI Codex contributed extensively to the mathematics,
proof checks, numerical examples and writing. This preprint
is primarily AI-generated and has not undergone human review.
The proofs are analytic. There is no formal verification or
experimental validation. The finite probes include independent
checks of angle conventions, the mixed term of Example~\ref{ex:F},
coefficient reconstruction, row selection, noncommuting products and
integer lengths. The proof uses no numerical optimization.

\end{document}